\documentclass[a4paper,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=230mm,centering]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Analytic aspects of rectangular Butson matrices},pdfauthor={GPT 6.2 and Teo 2.0}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{question}[theorem]{Question}
\newtheorem{introtheorem}{Theorem}

\title[Rectangular Butson matrices]{Analytic aspects of rectangular Butson matrices}
\author{GPT 6.2 and Teo 2.0}
\date{}
\begin{document}
\begin{abstract}
We study counting, row extensions and regularity for rectangular Butson matrices at fixed height and level. A cyclotomic lattice calculation gives counting asymptotics and concentration of the number of possible next rows along widths admitting an extension. The proportion with an irregular row quotient decays exponentially. At level $30$ we give a criterion involving $4$ multiplicities at a time and express the decay exponent by a finite entropy minimization, with numerical value $I_{30}\simeq0.0524443959$. We also discuss moment identities and some examples of square completions.
\end{abstract}
\maketitle
{\hypersetup{linkcolor=magenta}\color{magenta}\tableofcontents}

\section*{Introduction}
Butson matrices have entries among roots of unity and mutually orthogonal
rows. The square case was introduced by Butson \cite{Butson}. Here we
study rectangular matrices at fixed height and level, asking how many
there are, how many rows can be added, and how their orthogonality
relations decompose into elementary vanishing sums.

Write $\mathbb Z_q$ for the group of $q$-th roots of unity. An
$M\times N$ partial Butson matrix satisfies $HH^*=NI_M$.
We denote the set of these matrices, with rows and columns in order,
by $B_M(N,q)$, and write $B(N,q)=B_N(N,q)$ for the square case.
There are $q^{MN}$
arrays before imposing orthogonality. Giving every array the same weight,
the fraction we keep is
\[
                    P_M(N,q)=\frac{|B_M(N,q)|}{q^{MN}}
\]
at level $q$. We call a width \emph{admissible} when at least one array
is kept. Choosing a uniform partial matrix means choosing uniformly
from this smaller list. We often divide each column by its $1$st entry. This makes the $1$st row all $1$, and every resulting array has exactly
$q^N$ preimages.

Adjoining a row $v\in\mathbb Z_q^N$ gives the Gram matrix
\[
 \begin{pmatrix}NI_M&Hv^*\\vH^*&N\end{pmatrix}
\]
in which the last column records all $M$ tests on $v$. The number of
rows passing these tests can depend on $H$. We study its average and
ask how well that average describes an individual matrix.

De Launey and Levin \cite{DLL} counted sign matrices by recording what
each column adds to the row inner products. Davis \cite{Davis} developed
this Fourier approach for growing height, obtaining a counting expansion
at the cubic scale. Lin \cite{Lin} obtained asymptotic counts in the
larger range $N/(M^2\log(2\pi N))\to\infty$, with $4\mid N$.
His estimates for row extensions also imply concentration in that range.
These results already include the fixed-height real counting and
concentration statements considered here.

Our aim here is to explore such questions for the Butson matrices, as
a continuation of \cite{Banica}. We keep the height and level fixed.
At prime levels the counting problem was treated by Montgomery
\cite{Montgomery}; we examine the cyclotomic lattice calculation at
general level. There are $d=\binom M2$ tests, one for each pair of
rows. Each succeeds with probability $P_2(N,q)$. We compare their
joint probability with the product.

\begin{introtheorem}\label{intro-count}
Fix $M,q\ge2$ and put $d=\binom M2$, $h=\Phi_q(1)$, where $\Phi_q$
is the $q$-th cyclotomic polynomial. We have
\[
                   P_M(N,q)\sim h^{\binom{M-1}{2}}P_2(N,q)^d
\]
as $N$ tends to infinity through admissible widths.
\end{introtheorem}

Here and below $f\sim g$ means that $f/g$ tends to $1$. The correction factor counts congruences between the tests. It is $1$ if $q$ has at least $2$ distinct prime divisors.
Write $R(H)$ for the number of possible next rows. Its mean is already determined by these counts. Each $(M+1)$-row matrix occurs exactly
once if we take every $M$-row matrix and list all its extensions. Thus
\[
                    E(R(H))=\frac{|B_{M+1}(N,q)|}{|B_M(N,q)|}
\]
for the uniform choice of $H$. Here $E$ and $P$ denote
expectation and probability. Counting $2$ candidates for the same place
tells us how much their number varies from matrix to matrix.

At fixed height and level this count of candidates gives concentration
of $R(H)$ around its mean, along widths admitting one more row.
The argument uses graphs to specify which pairs of rows must be
orthogonal, and applies to every level $q$.

The rows already present pose a different question. For $i\ne j$, the
quotients $H_{ik}\bar H_{jk}$ sum to zero. One way to get zero is to
take all $p$-th roots for a prime $p\mid q$ and multiply them by a
common $q$-th root. Can we partition the $N$ quotients into such
\emph{prime cycles}? A matrix is regular if this can be done for every
pair of rows. Let $r_M(N,q)$ be the proportion of irregular matrices.

\begin{introtheorem}\label{intro-regularity}
At fixed $M,q\ge2$ we have $r_M(N,q)=O_{M,q}(e^{-c_qN})$ along
admissible widths, for some $c_q>0$ depending only on $q$. At level
$30$ there is a constant $I_{30}>0$ such that
\[
                  \lim_{N\to\infty}-\frac1N\log r_M(N,30)=I_{30}
\]
for every fixed $M\ge2$.
\end{introtheorem}

The regularity discussion starts with the $6$-term example in
\cite{Banica,BBS}, which admits no partition into cycles. At level $30$
we use inequalities involving $4$ multiplicities at a time to recognize
such failures. The usual word counts with prescribed multiplicities
then give the exponential rate. We also recall determinant moment
identities and discuss some completion examples. These fixed-height
estimates do not settle regularity or completion for general squares.

The paper is organized as follows. Section~\ref{sec:count} counts thin
Butson matrices, and Section~\ref{sec:extensions} studies the number
of possible next rows. Section~\ref{sec:regular} proves exponential
rarity of irregular quotients. Sections~\ref{sec:four} and~\ref{sec:rate}
give the regularity criterion and exponential rate at level $30$.
Section~\ref{sec:moments} studies moments of the Gram determinant,
and Section~\ref{sec:square} discusses square completions.
We would like to thank Claude for useful discussions.

\section{Counting thin Butson matrices}\label{sec:count}
Hadamard matrices are square sign matrices with mutually orthogonal
rows. Butson matrices allow entries among roots of unity, and their
rectangular versions retain the same orthogonality condition. We
study how many such matrices exist when the number of rows and the
level are fixed and the width grows.

The smallest Fourier matrices illustrate the $2$ settings:
\[
 F_2=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 F_3=\begin{pmatrix}1&1&1\\1&w&w^2\\1&w^2&w\end{pmatrix}
\]
with $w=e^{2\pi i/3}$. Keeping any selection of rows preserves
orthogonality. Repeating every column the same number of times also
preserves it, while multiplying the squared row length by that number.
Our counts include these examples and all other ordered arrays, without
identifying matrices under row or column symmetries.

We start with $2$ rows. At prime level $p$, let $a_j$ be the number of
columns in which their quotient is $w^j$, with $w=e^{2\pi i/p}$.
Orthogonality says that $\sum_j a_j w^j=0$. The minimal polynomial of
$w$ is $1+x+\cdots+x^{p-1}$, so all $p$ counts must equal $N/p$.
Writing the entries as exponents identifies the general prime-level
problem with counting difference matrices over $\mathbb Z_p$.
Montgomery \cite{Montgomery} settled the question of \cite{Banica} at
prime level for $M\ge3$ and even allowed slow growth of $M$. For $2$
rows see \cite{Banica,Labelle,RS}.

At composite level many different lists of counts can give zero.
We use the same return-walk formulation, assigning a step to each
column and adding the steps. The lattice calculation gives the
following formula, which includes the known real and prime cases.

\begin{theorem}\label{count}
Fix $M,q\ge2$. With $d=\binom M2$ and $h=\Phi_q(1)$ we have
\[
                 P_M(N,q)\sim h^{\binom{M-1}{2}}P_2(N,q)^d
\]
along admissible widths as $N\to\infty$.
\end{theorem}
\begin{proof}
Set $w=e^{2\pi i/q}$ and $R=\mathbb Z[w]$. In the integral basis
$1,w,\ldots,w^{\varphi(q)-1}$ each root is a vector of integers.
A column with entries $w^{x_i}$ gives the step
$X=(w^{x_i-x_j})_{i<j}\in R^d$. The sum of the $N$ steps lists the
inner products above the diagonal of $HH^*$ \cite{Banica}. Each step
coordinate is a uniform root of mean zero. Distinct coordinates are
independent in pairs. For edges sharing a vertex, fix the entry at that
vertex. The other $2$ entries still give independent uniform quotients,
whatever the value fixed.
The covariance matrix therefore has $d$ identical diagonal blocks and
zeros elsewhere. Each block is nonsingular since the centered support
spans the cyclotomic vector space.

The return estimate has $2$ ingredients. Consider first an ordinary
sign walk on the integers. After $N$ steps its position has the parity
of $N$. A bell curve approximates its shape, but at even time only
every $2$nd integer shares the mass. At the origin the spacing $2$
accounts for the factor $2$ in $\binom N{N/2}2^{-N}\sim2/\sqrt{2\pi N}$.
In higher dimension the spacing is the volume of a lattice cell.
For a centered step in $\mathbb Z^s$ with finite support and nonsingular
covariance $\Sigma$, let $\Lambda$ be generated by differences of
support points. If $v$ is one support point then the sum $S_N$ lies
in $Nv+\Lambda$. The lattice local limit theorem \cite{Lawler} gives
\[
          P(S_N=0)\sim\frac{[\mathbb Z^s:\Lambda]}
                            {(2\pi N)^{\frac{s}{2}}\sqrt{\det\Sigma}}
\]
along widths for which this coset contains zero. In our walk the
determinant already factors into the $d$ $1$-edge determinants.
It remains to compare the spacings.

For one edge, the differences between roots generate the ideal
$I=(w-1)R$. Independent edge walks would have difference lattice
$I^d$. Let $\Lambda$ be the actual joint difference lattice.
To isolate the edge $ij$, increase $x_i$ and $x_j$ by one, separately
and together, and take the alternating sum at the $4$ corners. Only
coordinate $ij$ survives. Up to sign its value is
$w^{x_i-x_j}(w-1)(w^{-1}-1)$. As the exponent varies these values
generate $I^2$ on this edge. Doing this for each edge gives
\[
                      (I^2)^d\subset\Lambda\subset I^d
\]
inside $R^d$.

We may now count in a finite group. Multiplication by $w-1$ identifies
$I/I^2$ with $R/I$, and setting $w=1$ identifies the latter with
$\mathbb Z_h$. Subtract the step with all exponents zero.
The congruence $w^x-1=x(w-1)\ (I^2)$ identifies the remaining
edge labels with the differences $x_i-x_j$ of vertex labels modulo $h$.
All such labels occur, since evaluating the cyclotomic factorization
of $1+x+\cdots+x^{q-1}$ at $1$ gives $h\mid q$. $2$ vertex labelings
have the same differences precisely when they differ by a constant.
There are thus $h^{M-1}$ possible difference lists among $h^d$ lists
of edge labels. Their index is
\[
                    [I^d:\Lambda]=h^{d-M+1}=h^{\binom{M-1}{2}}
\]
as required.
\end{proof}

The script \texttt{latticecheck.py} computes this index directly from
the column steps by integer row reduction. It agrees with the formula
in $13$ cases at levels between $2$ and $12$, with heights $3$, $4$ and $5$.

The same calculation locates the admissible widths for large $N$.
The cyclotomic factorization gives $h=1$ if $q$ has at least $2$ distinct prime
divisors, so $\Lambda=R^d$ and all sufficiently large widths occur.
If $q=p^a>2$, then $h=p$ and reduction modulo $I$ forces $p\mid N$.
Conversely $p=\prod_{(t,q)=1}(1-w^t)$ belongs to $I^{\varphi(q)}\subset I^2$,
so $p\mid N$ suffices for the return coset. At level $q=2$, $2$ rows require
even width. With $3$ or more rows the constant edge label given by $N/2$ modulo $2$
has to be a vertex difference. Its sum around any triangle is zero
precisely when $4\mid N$, which gives all sufficiently large admissible widths.

For explicit constants put $s=\varphi(q)$. Labelle and Lacasse
\cite[Theorem 3.2]{Labelle} give
\[
 P_2(N,q)\sim\frac{h}{(2\pi N)^{\frac{s}{2}}}
            \left(\frac{q^s}{\prod_{p\mid q}p^{\frac{s}{p-1}}}\right)^{\frac{1}{2}}
\]
with the product over the prime divisors of $q$. Substitution in Theorem~\ref{count} yields
\[
                P_M(N,p)\sim
                \frac{p^{\binom{M-1}{2}+\frac{pd}{2}}}{(2\pi N)^{\frac{(p-1)d}{2}}}
\]
at prime level $p$. For signs this recovers the factor $2^{(M-1)^2}$ of
\cite{DLL}.

$3$ examples give
\[
 P_3(N,3)\sim\frac{243\sqrt3}{(2\pi N)^3},\quad
 P_3(N,4)\sim\frac{16}{\pi^3N^3},\quad
 P_M(N,30)\sim\left(\frac{1125}{(2\pi N)^4}\right)^d
\]
along the admissible widths. The $1$st agrees with \cite{Banica}. At
level $4$ the $3$-edge probability is asymptotically twice the product
of the $3$ $1$-edge probabilities. At level $30$ the product itself is
asymptotically exact for every fixed height.

The script \texttt{ptwocheck.py} counts returning walks by integer
dynamic programming at levels $4,6,8,9,12$. At level $4$, the ratios
of $P_2$ to its asymptotic equivalent are approximately
$0.9876,0.9938,0.9969$ at widths $40,80,160$.
The script \texttt{pthreecheck.py} performs the joint calculation for
$3$ rows. At level $4$ it gives
\[
 \frac{P_3(N,4)}{P_2(N,4)^3}\simeq1.8193,\ 1.8403,\ 1.8760
\]
at widths $8,12,16$, illustrating the limiting factor $2$.
The walk counts are exact integers; the displayed ratios are rounded.

\section{Adding one row}\label{sec:extensions}
For a partial matrix $H$, let $R(H)$ count the rows $v\in\mathbb Z_q^N$ with
$Hv^*=0$, including all $q$ scalar multiples of each solution. Counting
extensions once by their initial block and once by their full array gives
\[
               E(R(H))=q^N\frac{P_{M+1}(N,q)}{P_M(N,q)}
\]
under the uniform distribution on $M$-row partial matrices.
In what follows, $\mathbb I$ denotes the all-$1$ matrix whose size fits.
For $2$ sign rows one can already see the answer for each $H$. Change
column signs and reorder the columns to give the array
\[
 \begin{pmatrix}\mathbb I&\mathbb I\\
                 \mathbb I&-\mathbb I\\ x&y\end{pmatrix}
\]
with $x,y$ the $2$ halves of the candidate. Its inner products with
the old rows are the sum and the difference of the $2$ block sums.
Both vanish precisely when each block is balanced. Thus
$R(H)=\binom{N/2}{N/4}^2$ for $4\mid N$, whereas $R(H)=0$ when $N/2$ is odd.

To test whether a small fraction of matrices accounts for most
extensions, choose $2$ candidates for the \emph{same} next row.
There are $R(H)^2$ ordered choices for a given $H$, allowing repetitions.
The Gram matrix of the enlarged array is
\[
 \begin{pmatrix}
 NI_M&0&0\\
 0&N&v_1v_2^*\\
 0&v_2v_1^*&N
 \end{pmatrix}
\]
when $v_1,v_2$ each extend $H$. Their mutual inner product is unrestricted.
A graph records exactly which pairs we test. Its vertices
carry independent uniform rows, and an edge asks that its endpoints be
orthogonal. Write $P_G(N,q)$ for the probability that all tests succeed.
For the complete graph $K_M$ this is $P_M(N,q)$.

For a tree, its edge quotients and one vertex entry determine a column
uniquely. The edge quotients are therefore independent, giving
\[
                         P_G(N,q)=P_2(N,q)^e
\]
at every width. For a general connected graph, the $e-v+1$ edges
outside a spanning tree account for the correction in the next formula.

\begin{lemma}\label{graph}
Let $G$ be a fixed connected simple graph on $v\ge2$ vertices with $e$
edges. For fixed $q$ we have
\[
                 P_G(N,q)\sim h^{e-v+1}P_2(N,q)^e
\]
along widths admitting the prescribed orthogonalities.
\end{lemma}
\begin{proof}
Retain just the edge coordinates of $G$ in the proof of
Theorem~\ref{count}. The covariance has one block per edge, and the
$4$-corner difference still isolates $I^2$ in any chosen coordinate.
Modulo $(I^2)^e$ the difference lists come from vertex labels modulo
$h$. On a connected graph the differences on a spanning tree determine
every label once the $1$st is fixed. Thus the image has $h^{v-1}$
elements in an ambient group of order $h^e$. Admissibility puts zero
in the return coset and the local limit formula gives the result.
\end{proof}

The graph estimate gives the following fixed-height moment formula.
At level $2$, its concentration conclusion is already contained in
Lin's extension estimates \cite{Lin}.

\begin{theorem}\label{extension}
Fix $M,q\ge2$ and put $b=q^N h^{M-1}P_2(N,q)^M$. Along widths
admissible for $M+1$ rows we have
\[
                        E\left(\left(\frac{R(H)}{b}\right)^s\right)\longrightarrow1
\]
for every fixed positive integer $s$. In particular $R(H)/b\to1$ in
mean square and $P(R(H)>0)\to1$.
\end{theorem}
\begin{proof}
Form $G_s$ by joining each of $s$ candidate vertices to every vertex
of $K_M$, leaving the candidates mutually unjoined. For each partial
matrix $H$ there are $R(H)^s$ ordered lists of candidates, and there
are $q^{sN}$ unrestricted lists. Summing over $H$ gives
\[
              E(R(H)^s)=q^{sN}\frac{P_{G_s}(N,q)}{P_M(N,q)}
\]
at every admissible width for $M$ rows. If one more row is possible,
repeating it realizes $G_s$. Relative to $K_M$ we have added $s$
vertices and $sM$ edges. In Lemma~\ref{graph} the extra factors are
therefore $P_2^{sM}$ and $h^{s(M-1)}$, giving $b^s$ after multiplication
by $q^{sN}$. To read the $1$st $2$ moments, put $Z=R(H)/b$. Then
$E((Z-1)^2)=E(Z^2)-2E(Z)+1\to0$. On the event
$R(H)=0$ the squared deviation is $1$, so that event has probability
tending to zero.
\end{proof}

\section{Exponential rarity of irregular quotients}\label{sec:regular}
Let us return to a fixed height $M$ and a fixed level $q$. For each pair of
rows, list their $N$ entrywise quotients with repetitions. Orthogonality
says that their sum vanishes. Regularity asks for a partition into
cosets of prime-order subgroups, with one copy of each member in each
coset. The partition may depend on the pair of rows \cite{BBS,BOP}.

The $1$st level at which these $2$ conditions differ is $30$.
We recall the example from \cite{Banica,BBS}:
\[
 \begin{pmatrix}
 1&1&1&1&1&1\\
 w^5&w^6&w^{12}&w^{18}&w^{24}&w^{25}
 \end{pmatrix}
\]
with $w=e^{2\pi i/30}$. In exponent notation take the pentagon
$P=\{0,6,12,18,24\}$, the triangle $T=\{5,15,25\}$ and the antipodal
pair $L=\{0,15\}$. Reading the $2$nd row against the $1$st gives
the multiplicity vector
\[
                         1_P+1_T-1_L
\]
because the deleted terms are $0$ in $P$ and $15$ in $T$. All $3$
cycles sum to zero, so the rows are orthogonal. The $6$ surviving
exponents contain no full cycle of step $15$, $10$ or $6$. Repeating
each term leaves this obstruction in place \cite{Banica,BBS}.

Instead add one copy of \emph{every} root. The missing pair $L$ can now
be taken from that copy, leaving $14$ antipodal pairs. Along with
$P$ and $T$ they partition the enlarged sum. The next $2$ lemmas put
a bound on the number of full copies needed for this operation.

Let $a_j$ count the occurrences of $w^j$ at general level $q$, with
$w=e^{2\pi i/q}$. Write $u=(1,\ldots,1)$ for one copy of all roots.
A cycle $C$ will also denote its indicator vector. The cosets of its
prime subgroup partition $\mathbb Z_q$, so both $u$ and $u-C$ are regular.

\begin{lemma}\label{signed}
For some $K_q\ge1$, each integral relation $\sum_j a_j w^j=0$ is a signed
sum of at most $K_q\|a\|_\infty$ prime cycles, counted with repetitions.
\end{lemma}
\begin{proof}
The integral assertion of R\'edei, de Bruijn and Schoenberg
\cite{LL,Schoenberg} gives the identity
\[
                      \ker(ev)=\sum_C\mathbb Z C
\]
for $ev(a)=\sum_j a_jw^j$. Here is the elimination behind it.
Factor $q=\prod_h p_h^{b_h}$ and express a root as the product of
its prime-power coordinates. In coordinate $h$ put $m_h=p_h^{b_h-1}$.
The exponents $r+s m_h$ with fixed $0\le r<m_h$ and $0\le s<p_h$
form one prime cycle. Replace its last term by the negative sum of
its other terms. After doing this in every coordinate, the surviving
products span $\mathbb Q(w)$ and number precisely
$\prod_h m_h(p_h-1)=\varphi(q)$. They are therefore independent.
Every integral relation has reduced to zero using integral cycle relations.

For the length bound choose an integral basis $b_i$ of the kernel.
Fix a signed expression of length $L_i$ for each basis element.
For $a=\sum_i t_i b_i$ the number of cycles is at most
\[
                      \sum_i L_i|t_i|\le(\max_i L_i)\sum_i|t_i|
\]
by concatenating these expressions. Solving for the $t_i$ with a fixed
nonsingular minor of the basis matrix bounds this by $K_q\|a\|_\infty$.
\end{proof}

For a level with at most $2$ distinct prime divisors every relation with coefficients $a_j\ge0$ is already a sum of positive cycles \cite[Section 3]{LL}.
For other levels we shall use the full copies present in a nearly
balanced multiset to absorb the minus signs.

\begin{lemma}\label{near}
There is $\delta_q>0$ such that a vanishing multiset of $N$ roots is
regular whenever each multiplicity lies within $\delta_qN$ of $N/q$.
\end{lemma}
\begin{proof}
Set $m=\min_j a_j$. Remove $m$ full copies and apply Lemma~\ref{signed}
to $a-mu$. Denote the positive cycles by $C_i$ and the $t$ negative
ones by $-C'_j$. We have
\[
                a=(m-t)u+\sum_i C_i+\sum_{j=1}^t(u-C'_j)
\]
and all summands on the right are regular when $m\ge t$. Now
$t\le K_q(\max_j a_j-m)$. Take $\delta_q=1/[q(2K_q+1)]$.
The spread of the counts is at most $2\delta_q N$, while their minimum
is at least $N(1/q-\delta_q)=2K_q\delta_q N$. This gives $m\ge t$.
\end{proof}

Before we impose orthogonality, each quotient count is a sum of $N$
independent $0$-or-$1$ choices. After imposing it, the columns become
dependent. Let $B$ be the event that some multiplicity is outside the interval of
Lemma~\ref{near}, and $O$ the event of orthogonality. The fraction of
orthogonal arrays exhibiting this imbalance is $P(B\cap O)/P(O)$,
at most $P(B)/P_M(N,q)$. A polynomial
lower bound for this denominator will suffice.

\begin{lemma}\label{denom}
For fixed $M,q$ there is $b_{M,q}>0$ such that
\[
                     P_M(N,q)\ge b_{M,q}(N+1)^{-q^M}
\]
at every admissible width.
\end{lemma}
\begin{proof}
There are $L=q^M$ different columns. If $L\mid t$, use each column
$t/L$ times. Each quotient then takes each root equally often, giving
orthogonal rows in any column order. A count vector $v$ for independent
uniform columns has probability $t!/(L^t\prod_j v_j!)$. Moving one unit
from a larger count to a smaller one increases this probability whenever
the counts differ by at least $2$. Thus the balanced vector has maximum
probability. At most $(t+1)^L$ vectors share total probability $1$, so
\[
                    P(\text{balanced counts})\ge(t+1)^{-L}
\]
for each multiple of $L$, including zero.

For each occurring residue modulo $L$, take one partial matrix of its
smallest admissible width $s$. Prescribe its columns at the start,
at cost $L^{-s}$, and use balanced counts in the remaining $N-s$ columns.
The $2$ blocks together are orthogonal. Take the smallest $L^{-s}$
over these finitely many residues.
\end{proof}

\begin{theorem}\label{main}
For fixed $M,q\ge2$ the proportion of irregular ordered partial Butson
matrices satisfies
\[
                         r_M(N,q)=O_{M,q}(e^{-c_qN})
\]
along admissible widths, with $c_q>0$ depending only on $q$.
\end{theorem}
\begin{proof}
For independent uniform entries, the count $a_j$ of a specified root
in a given row quotient has the binomial law with parameters $N,1/q$.
Hoeffding's inequality \cite{Hoeffding} gives
\[
                    P(|a_j-\frac{N}{q}|\ge Nt)\le2e^{-2Nt^2}
\]
for $t>0$. One can get the bound directly by weighting a word by
$e^{s a_j}$. For a single indicator $X$ put
$F(s)=\log E\left(e^{s(X-E(X))}\right)$. Then $F(0)=F'(0)=0$
and $F''(s)=p_s(1-p_s)\le1/4$, where $p_s$ is the success probability
after the weights of the $2$ outcomes are multiplied by $e^{sX}$ and
renormalized. Hence $F(s)\le s^2/8$. Independence multiplies the
weights across columns, and on the upper-tail event the centered
weight is at least $e^{sNt}$. This gives $\exp(-sNt+Ns^2/8)$.
Choose $s=4t$ and use the same argument for the lower tail.

By Lemma~\ref{near}, an irregular orthogonal array must violate one of
these bounds on multiplicities with $t=\delta_q$. Summing the tail
probabilities and dividing by the denominator of Lemma~\ref{denom} gives
\[
 r_M(N,q)\le\frac{2q\binom M2}{b_{M,q}}(N+1)^{q^M}e^{-2\delta_q^2N}
\]
for the $q$ roots and $\binom M2$ pairs. At fixed $M,q$ the polynomial
is absorbed by $e^{\delta_q^2N}$, so $c_q=\delta_q^2$ works.
\end{proof}

The order of the quantifiers matters here. The exponential rate can
be chosen using $q$ alone, but the constant in the estimate and the
width from which it applies may depend on $M$. In particular the
polynomial in the proof has degree $q^M$. The fixed-height conclusion
therefore gives no estimate on the diagonal $M=N$. Square matrices
require separate control of how often an irregular pair can be completed.

\section{4 multiplicities at level 30}\label{sec:four}
The $6$-term example used a pair, a triangle and a pentagon. At
level $30$ these exhaust the prime cycles. Lay out $2$ $3\times5$
arrays, one for each sign. With $w=e^{2\pi i/30}$, $\omega=w^{10}$
and $\eta=w^6$, fill them according to the rule
\[
 \begin{array}{c|c}
 \text{root}&\text{multiplicity}\\ \hline
 \omega^i\eta^j&A_{ij}\\
 -\omega^i\eta^j&B_{ij}
 \end{array}
\]
for $i$ modulo $3$ and $j$ modulo $5$. A pair uses the same cell
in both arrays. A pentagon uses a whole row in one array, and a
triangle uses a whole column. Our task is to cover these $2$ arrays
with the available cycles, using every entry the prescribed number of times.

For example, the earlier $6$-term sum is
$-\omega-\omega^2+\eta+\eta^2+\eta^3+\eta^4$. Its arrays are
\[
 A=\begin{pmatrix}0&1&1&1&1\\0&0&0&0&0\\0&0&0&0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&0&0&0&0\\1&0&0&0&0\\1&0&0&0&0\end{pmatrix}
\]
with rows and columns indexed from $0$. Their supports are disjoint,
and neither array contains a full row or column. Thus no prime cycle
can be removed, although the corresponding sum vanishes.

The differences $D_{ij}=A_{ij}-B_{ij}$ eliminate the pairs. Vanishing
of the original sum amounts to the condition
\[
                            D_{ij}=u_i+v_j
\]
with integers $u_i,v_j$. Indeed the map $\mathbb Q^{15}\to\mathbb Q(\omega,\eta)$
sending a cell to $\omega^i\eta^j$ has image of dimension $\varphi(15)=8$. Arrays
of the indicated form lie in its kernel because every row and column
sums to zero. Their dimension is $3+5-1=7$, so they fill the kernel.
For integral $D$ take $u_i=D_{i0}$ and $v_j=D_{0j}-D_{00}$.
Every other choice is obtained by adding $t$ to all $u_i$ and
subtracting it from all $v_j$.

\begin{theorem}\label{four}
A vanishing multiset of $30$th roots is regular if and only if
\[
                       A_{ij}\le B_{ij}+A_{ik}+A_{l j}
\]
for every choice of $i,j,k,l$. It suffices to test $k\ne j$ and
$l\ne i$.
\end{theorem}
\begin{proof}
In any covering let $x_i$ be the number of positive pentagons along
row $i$ minus the number of negative ones. Define $y_j$ in the same
way for the triangles along column $j$. The pairs contribute equally
to $A$ and $B$, so $D_{ij}=x_i+y_j$. Thus $x_i=u_i+t$, $y_j=v_j-t$
for a single integer $t$.

If a whole row is used in both signs, its $2$ pentagons can be
replaced by $5$ pairs. The same holds for $2$ opposite triangles.
It suffices, then, to use $|x_i|$ pentagons and $|y_j|$ triangles
in their indicated signs. At cell $ij$ they demand $x_i^++y_j^+$
positive entries, where $x^+=\max(x,0)$. This demand is the largest
of $0,x_i,y_j,x_i+y_j$. The last quantity is $A_{ij}-B_{ij}$.
Consequently the cycles fit on the positive side exactly when
$x_i,y_j\le A_{ij}$. Their positive and negative demands differ by
$D_{ij}$, so the $2$ leftovers agree cell by cell and can all be paired.

The choice of $t$ must therefore satisfy
\[
       v_j-\min_l A_{l j}\le t\le\min_k A_{ik}-u_i
\]
for each row $i$ and column $j$. The endpoints are integers.
A common choice exists precisely when each lower bound is at most
each upper bound. Substituting $u_i+v_j=A_{ij}-B_{ij}$ gives the
assertion. When $k=j$ or $l=i$ the inequality is automatic.
\end{proof}

The criterion also gives a convenient test which uses only the
smallest and largest multiplicities.

\begin{corollary}\label{three}
If all $30$ multiplicities of a vanishing sum lie between $m$ and $3m$,
the sum is regular. The factor $3$ is best possible.
\end{corollary}
\begin{proof}
The largest possible left side in Theorem~\ref{four} is $3m$, and
the smallest right side is $3m$. To see sharpness, write the earlier
$6$ terms as $S=\{-\omega,-\omega^2,\eta,\eta^2,\eta^3,\eta^4\}$.
At cell $01$ we have $A_{01}=1$ and $B_{01}=A_{00}=A_{11}=0$.
For $m\ge1$, add $2m+1$ copies of $S$ to $m$ full copies of all
roots. This gives
\[
                      A_{01}>B_{01}+A_{00}+A_{11}
\]
with left side $3m+1$ and right side $3m$. The ratio of the
largest to the smallest count is $(3m+1)/m$, tending to $3$.
\end{proof}

In particular $\delta_{30}=1/60$ works in Lemma~\ref{near}, since the counts
then lie between $N/60$ and $N/20$. Lascabettes, Ali, Popoff and Andreatta
\cite{Music} study minimal vanishing sets at orders $2pr$ for distinct
odd primes $p,r$. For our ordered columns, arbitrary multiplicities
are allowed. A strict violation of the $4$-count test describes exactly
which lists of multiplicities we have to count.

The script \texttt{fourcheck.py} compares this criterion with an
exhaustive cycle-decomposition search on each of $18402$ randomly
generated vanishing multisets, of which $16493$ are irregular. There
are no disagreements on this sample. It also checks the sharpness
examples for $m=1,2,3$, using integer multiplicities and a fixed seed.

\section{The exponential rate}\label{sec:rate}
Suppose we are given the $30$ multiplicities of a quotient. The criterion
tests inequalities involving $4$ of them at a time, and the multinomial
formula counts the words with this list. The most frequent lists which
fail the test determine
the exponent in $r_M(N,30)$. We first identify which frequency vectors
can be approached by vanishing sums.

Divide all counts by $N$. The resulting vector $f=(f_x)_{x\in\mathbb Z_{30}}$
has coordinates $f_x\ge0$ of sum $1$. Again write $A,B$ for its $2$
arrays. Let $V$ be the set of such real vectors for which $A-B$ has
the additive form $A_{ij}-B_{ij}=u_i+v_j$. Equivalently, the alternating sum
of $A-B$ on each rectangle vanishes. These integer linear equations
make $V$ a rational polytope. In the coordinates of the roots we have
\[
                          \sum_{x\in\mathbb Z_{30}}f_x x^s=0
\]
for each reduced residue $s$ modulo $30$. Indeed each row or column
cycle vanishes at all $8$ conjugates. These $8$ characters are
linearly independent, and, pairing conjugates, impose $8$ real
conditions. This is exactly the codimension of the additive condition
on the arrays. For rational frequencies the single equation at $s=1$
already implies the others by conjugation. Passing to real frequencies
requires keeping all the integer linear relations.

Fix the test at the corner $00$, with other cells $01$ and $10$,
and put $T(f)=A_{00}-B_{00}-A_{01}-A_{10}$. Strict positivity means
that this test fails. Permuting rows and columns in both sign layers
carries any nontrivial test to this $1$ and preserves $V$. For the
cost of a vector write $J(f)=\sum_x f_x\log(30f_x)$, with $0\log0=0$.
This is its entropy relative to the uniform distribution. For instance the $6$-term example uses $6$ distinct roots in equal
proportions. It has $J=\log5$. Indeed, restricting each letter of a uniform
word to this $6$-letter alphabet already costs a factor $1/5$ per
column. Requiring all $6$ counts to be equal costs only a polynomial
factor, as the multinomial formula below will show.
Consider the number
\[
                 I_{30}=\min_{\substack{f\in V\\T(f)\ge0}}J(f)
\]
for this $1$ corner. The minimum allows equality, while an actual
irregular quotient requires a strict violation. We check that their
costs agree.

\begin{lemma}\label{domain}
We have $0<I_{30}<\infty$. The same value is the infimum of $J(f)$
over rational $f\in V$ with $T(f)>0$.
\end{lemma}
\begin{proof}
Normalize the $6$-term example of Corollary~\ref{three} by its length.
Swapping columns $0$ and $1$ moves its violation to $00$. Mix it with
a small rational fraction of the uniform law to obtain a rational
vector $g$ with positive coordinates and $T(g)>0$. Thus the feasible
set is nonempty. It is compact. Convexity of $x\log x$ gives $J\ge0$
with equality only at the uniform law, where $T=-2/30$. This proves
strict positivity and finiteness of the minimum.

For any minimizer $f_*$ consider
\[
                         f_t=(1-t)f_*+tg
\]
with $0<t<1$. All its coordinates are positive and $T(f_t)>0$.
The defining affine equations have rational coefficients and a rational
solution. Gaussian elimination therefore gives rational points dense
in their solution space. Sufficiently close approximations to $f_t$
preserve the strict inequalities. Taking $t\downarrow0$ and using
continuity of $J$ gives the assertion.
\end{proof}

\begin{theorem}\label{sharp}
At level $30$ all sufficiently large widths are admissible, and
\[
                  \lim_{N\to\infty}-\frac1N\log r_M(N,30)=I_{30}
\]
for every fixed $M\ge2$.
\end{theorem}
\begin{proof}
On an alphabet of size $s$, a frequency vector $f$ with integral counts
$Nf_j$ represents $N!/\prod_j(Nf_j)!$ distinct words. Dividing by $s^N$
gives its probability for independent uniform letters. The factorial
estimate $\log a!=a\log a-a+O(\log(a+1))$ now gives
\[
              \log P(f)=-N\sum_j f_j\log(sf_j)+O_s(\log(N+1))
\]
uniformly over the possible lists. There are at most $(N+1)^s$ lists.
Thus, when summing over a collection of lists, even taking the largest
probability and multiplying it by their total number changes its
logarithm by only $O_s(\log(N+1))$. This is the method of types
\cite{Csiszar}. At $s=30$ the cost in the formula is exactly $J(f)$.

For one pair of independently chosen rows, its quotients are uniform
independent letters. If the quotient vanishes and is irregular, $f\in V$
and some corner has a strict violation. The cost at any such corner
is at least $I_{30}$ by symmetry. Sum over the lists and over the
$\binom M2$ pairs, then divide by the conditioning probability in
Lemma~\ref{denom}. The result is
\[
                 \liminf_{N\to\infty}-N^{-1}\log r_M(N,30)\ge I_{30}
\]
since the logarithms of all polynomial factors are $o(N)$.

For the converse we must realize a bad pair while making \emph{all}
rows orthogonal. Fix rational $f\in V$ with $T(f)>0$. Divide each
column by its $1$st entry. A dephased column is a uniform letter in
$\mathbb Z_{30}^{M-1}$. Prescribe a list of these columns with frequencies
\[
                     g(z,y_3,\ldots,y_M)=f_z\,30^{-(M-2)}
\]
where $z$ is the $2$nd entry. For each $z$ this list uses all choices
of the remaining $M-2$ entries equally often. Thus the $1$st $2$ rows
have quotient frequencies $f$, and every other row pair has mean
quotient zero. If $b$ clears the denominators of $g$ and $b\mid N$,
every prescribed count is an integer and every ordering of the list gives an
orthogonal matrix with an irregular pair. Its entropy cost per column is
\[
                    \sum g\log(30^{M-1}g)=\sum_z f_z\log(30f_z)=J(f)
\]
because the remaining entries occur in precisely their usual proportions.
This explains why the same exponential rate can work at every fixed height.

To attain all large widths choose $2^a,3^c\ge M$. Taking $M$ rows
from the tensor powers $F_2^{\otimes a}$ and $F_3^{\otimes c}$ of the
Fourier matrices gives level-$30$ partial matrices of $2$ coprime
widths. Here $F_p=(e^{2\pi i st/p})_{0\le s,t<p}$. Concatenation gives
every combination of the widths with integer coefficients $\ge0$ and hence every sufficiently
large one. In each residue class modulo $b$ fix one such dephased block
of width $s$. Prescribe it at the start and put the exact frequencies
$g$ on the remaining $N-s$ columns. The fixed block has constant
probability cost and changes the $4$-count difference by a bounded
integer. The total excess is $(N-s)T(f)+O_{M,f}(1)>0$ for large $N$.
The word count gives
\[
                   r_M(N,30)\ge\exp\{-NJ(f)-O_{M,f}(\log(N+1))\}
\]
at these widths, since conditioning only increases the probability of
an event consisting entirely of orthogonal matrices. Lemma~\ref{domain}
allows $J(f)$ to approach $I_{30}$.
\end{proof}

The theorem determines the exponential rate, but gives no prefactor
for $r_M(N,30)$. For a fixed corner
the feasible set is convex, and strict convexity of $J$ gives a unique
minimizer. It lies on $T=0$ because from a point with $T>0$ a short step
towards the uniform law lowers $J$ and stays feasible. The minimizer
has positive coordinates: mixing a boundary point with the positive
feasible vector of Lemma~\ref{domain} decreases $J$ initially, since
the terms at zero coordinates have derivative $-\infty$.

We can therefore compute it by a smooth dual problem. For a root $x$,
let $c(x)\in\mathbb R^9$ record its coefficients in the $8$ rectangle
relations and in $T$. Use the rectangles
$D_{ij}-D_{i0}-D_{0j}+D_{00}$, where $D=A-B$, $i=1,2$ and
$j=1,\ldots,4$. Define
\[
 Z(\lambda)=\frac1{30}\sum_x e^{\lambda\cdot c(x)},\qquad
 f_\lambda(x)=\frac{e^{\lambda\cdot c(x)}}{30Z(\lambda)}
\]
for $\lambda\in\mathbb R^9$. The gradient of $\log Z$ is
$\sum_xf_\lambda(x)c(x)$, and its Hessian is the covariance matrix
of $c$ under $f_\lambda$. Solving for zero gradient enforces all
rectangle relations and $T=0$. The entropy identity
\[
 J(f)=\sum_x f_x\log\frac{f_x}{f_\lambda(x)}
             +\lambda\cdot\sum_xf_xc(x)-\log Z(\lambda)
\]
shows how to check optimality. If the last multiplier $\lambda_T$
is positive, the right side is at least $-\log Z(\lambda)$ on
$V\cap\{T\ge0\}$, with equality at a stationary $f_\lambda$.

Newton's method in \texttt{irate.py} gives
\[
 I_{30}\simeq0.052444395910,\qquad e^{-I_{30}}\simeq0.948907
\]
with $\lambda_T\simeq1.66300337536$. The largest constraint residual
in this computation is below $10^{-14}$, and the primal and dual
values agree within $10^{-14}$. A separate constrained minimization
from $20$ random starting points gives the same value. These are
floating-point checks, not certified intervals for the displayed digits.
The minimizing arrays, rounded to $3$ decimals in units of $1/30$, are
\[
 30A\simeq\begin{pmatrix}
 1.616&0.394&1.269&1.269&1.269\\
 0.535&0.687&0.875&0.875&0.875\\
 1.355&0.820&1.054&1.054&1.054
 \end{pmatrix}
\]
and
\[
 30B\simeq\begin{pmatrix}
 0.687&0.535&0.875&0.875&0.875\\
 0.394&1.616&1.269&1.269&1.269\\
 0.820&1.355&1.054&1.054&1.054
 \end{pmatrix}
\]
with the same indexing as the corner test. Swapping rows $0,1$ and
columns $0,1$, and exchanging the sign layers, preserves the feasible
set and the entropy. Indeed, on $V$ the rectangle relation gives
\[
              B_{11}-A_{11}-B_{10}-B_{01}=T(f)
\]
so the transformed corner test agrees with the original one.
Uniqueness explains this symmetry of the answer. The last $3$ columns
agree for the same reason. For comparison,
Theorem~\ref{main} uses the bound $c_{30}=1/3600$. We do not obtain
a closed expression for the minimizing vector or a prefactor for
$r_M(N,30)$.

\section{Moments of the Gram determinant}\label{sec:moments}
Go back to all $q^{MN}$ arrays, each with the same weight, and assume
$M\le N$. Give an array $X$ the score $D=\det(XX^*/N)$. Its normalized
rows have length $1$, so $D$ is their squared volume and $0\le D\le1$.
The score is $1$ precisely for an orthogonal array. Raising it to the
$k$-th power keeps the weight of every orthogonal array at $1$ and
reduces the weight of every other array. The question is how large
$k$ must be before this weighted count recovers the ordinary count.

For $3$ normalized rows, write their Gram matrix as
\[
 \frac{XX^*}{N}=
 \begin{pmatrix}1&a&b\\\bar a&1&c\\\bar b&\bar c&1\end{pmatrix}
\]
so that direct expansion gives
\[
 D=1-|a|^2-|b|^2-|c|^2+2Re(ac\bar b)
\]
in terms of the $3$ normalized inner products. The quadratic terms
measure each failure of orthogonality separately, while the last term
involves all $3$ pairs. At $a=b=c=0$ the squared volume is exactly $1$.

De Launey and Levin \cite{DLLnear} used submatrices of known Hadamard
matrices to obtain small row inner products and large determinants.
In the square sign case the identity $E(\det(X)^2)=N!$ goes
back to Tur\'an \cite{Turan}. Tao and Vu \cite{TV} study the typical
determinant by exposing the rows one at a time. If $d_i$ is the
distance from row $i$ to the span of its predecessors, starting with
the zero subspace, Gram--Schmidt gives
\[
                            \det(XX^*)=\prod_i d_i^2
\]
for rectangular matrices as well. A candidate perpendicular to all
the old rows contributes the full factor $N$.

We record the consequences of Cauchy--Binet and averaging powers of
roots of unity that will be used here.

\begin{proposition}\label{moments}
For fixed $M,N$ we have
\[
           E(D)=\frac{N!}{(N-M)!\,N^M},\quad
           \lim_{k\to\infty}E(D^k)=P_M(N,q)
\]
at every level $q\ge2$. For each positive integer $k$ the $k$-th
moment is the same at all levels $q>k$ and for uniform independent
entries on the unit circle.
\end{proposition}
\begin{proof}
Cauchy--Binet gives
\[
                        \det(XX^*)=\sum_J|\det X_J|^2
\]
over the $\binom NM$ choices of $M$ columns. In each squared determinant
a pair of different permutations leaves some centered entry occurring
only once, so its expectation is zero. Each of the $M!$ identical
pairs contributes $1$. Summing and dividing by $N^M$ proves the $1$st
formula. For the $2$nd, $D^k$ tends to the indicator of $D=1$
on a finite set.

In a monomial contributing to $D^k$, count an entry with sign $+1$
and its conjugate with sign $-1$. Its net exponent is between $-k$
and $k$, because each determinant uses an entry at most once. Averaging
a power over $\mathbb Z_q$ keeps precisely the multiples of $q$. For $q>k$
only net exponent zero survives, just as for circle averaging.
\end{proof}

The $1$st order at which the level can be seen already distinguishes
$2$ rows. Let $S$ be the sum of their $N$ independent quotients.
We have
\[
                \frac{XX^*}{N}=\begin{pmatrix}1&\frac{S}{N}\\ \frac{\bar S}{N}&1\end{pmatrix}
\]
and hence $D=1-|S|^2/N^2$. Write $E_\infty$ for circle
averaging. At order $q$ we get
\[
           E_q(D^q)-E_\infty(D^q)
                          =(-1)^q\frac{N(N-1)}{N^{2q}}
\]
by counting the extra monomials. Only $S^q\bar S^q$ can supply one.
A net exponent $q$ puts all $q$ positive factors at one index, then all
$q$ negative ones must be at a different index. There are $N(N-1)$
ordered pairs, each of coefficient $1$. Every term with a net exponent
$-q$ is already among these pairs.

The script \texttt{momentcheck.py} verifies this identity at
$(q,N)=(3,4),(4,3),(5,3),(3,5)$, as well as the agreement of the
lower moments with circle averaging. It groups the multinomial
coefficients by their exponents modulo $q$ and uses exact rational
arithmetic throughout.

Dembo \cite{Dembo} computed the $2$nd Gram determinant moment for
symmetric real entry laws, and Beck \cite{Beck} gives the general real
formula. At square size Nu\~nez Ponasso \cite{Nunez} studies maximal
determinants over roots of unity. For our counting problem the issue
is how closely a nonorthogonal array can approach the maximum and how
many arrays do so. For $2$ sign rows at even $N$ the sum $S$ takes the
values $2j$. The nearest nonzero value gives $D=1-4/N^2$ and its
probability relative to $S=0$ is
$\binom N{N/2+1}/\binom N{N/2}=N/(N+2)$. At $k$ comparable to $N^2$
these arrays still carry appreciable weight.

\begin{proposition}\label{scale}
Fix $M\ge2$ and let $N$ tend to infinity through admissible sign widths.
We have
\[
                 E(D^k)\sim P_M(N,2)
                 \quad\Longleftrightarrow\quad \frac{k}{N^2}\longrightarrow\infty
\]
for positive integers $k=k(N)$.
\end{proposition}
\begin{proof}
Record the row inner products in $x\in\mathbb Z^d$, $d=\binom M2$,
and write $p_N(x)$ for its probability. The local limit theorem used
in Theorem~\ref{count} gives $p_N(0)\asymp_M N^{-d/2}$. Also
$p_N(x)\le C_M N^{-d/2}$ uniformly, because taking absolute values in
Fourier inversion removes the unit phase depending on $x$, and only
the finitely many Gaussian peak neighborhoods contribute at this order.

Choose first a pair of rows attaining $\|x\|_\infty$. Its normalized
squared area is $1-\|x\|_\infty^2/N^2$, and all further squared
distances contribute factors at most $1$. Thus
\[
 0\le\frac{E(D^k)}{P_M(N,2)}-1
    \le C_M\sum_{x\in\mathbb Z^d-\{0\}}
                      e^{-\frac{k\|x\|_\infty^2}{N^2}}
\]
after separating off the orthogonal arrays. If $k/N^2\to\infty$,
each summand tends to zero. The number of points
with $\|x\|_\infty=j$ is $O_d((1+j)^{d-1})$ and for large $N$ their individual
weights are at most $e^{-j^2}$, a summable bound over the shells.

Conversely, take $x$ with entry $4$ on the $1$st pair and zero
elsewhere. The $4$-corner difference in Theorem~\ref{count} puts
this $x$ in the same return coset as zero. At this fixed point the
local limit theorem gives $p_N(x)/p_N(0)\to1$. Only a $2\times2$
block differs from the identity, and hence
\[
            D=\det\begin{pmatrix}1&\frac{4}{N}\\\frac{4}{N}&1\end{pmatrix}=1-\frac{16}{N^2}
\]
on this event. If $k/N^2\le C$ along a subsequence, these arrays alone
contribute at least $e^{-16C}+o(1)$ in excess of the mass at zero
after normalization. This proves necessity.
\end{proof}

\begin{question}\label{momentq}
For $4\mid N$ and growing $M$, in what range does $k/N^2\to\infty$
still suffice for $E(D^k)\sim P_M(N,2)$? For fixed $M$ at
level $30$, what scale replaces $N^2$?
\end{question}
At level $2$ every nonzero inner product is separated from zero by the
integer spacing. Already for $2$ rows at level $30$ an inner product
records only one complex embedding of a walk of integral dimension
$8$. Controlling that complex value alone leaves the other conjugates
uncontrolled.

\section{Square completions}\label{sec:square}
There are $2$ ways to choose a pair of orthogonal rows. We can choose
uniformly from the $2$-row partial matrices, as in Section~\ref{sec:regular}.
Or, when squares exist, we can take the $1$st $2$ rows of a uniform
square. To compare these experiments, let $C(H)$ count the ordered
square completions of a prescribed pair $H$ at the given level.
The $2$nd experiment gives $H$ probability
\[
                              \frac{C(H)}{|B(N,q)|}
\]
because each of its completions occurs once. Thus even an exact count
of the irregular pairs leaves a question about their weights.
The square Regularity Conjecture \cite{BBS} asks precisely whether
$C(H)=0$ for every irregular pair.

At level $30$ a counterexample must have a pair in which some root
occurs more than $3$ times as often as another, by
Corollary~\ref{three}. Large imbalances themselves do occur in squares.
In the Fourier matrix $F_{30}=(w^{ij})_{0\le i,j<30}$ the quotient
of rows $15$ and $0$ has $15$ plus signs, $15$ minus signs and
no other roots. These terms form $15$ antipodal pairs.

\begin{corollary}\label{amplify}
An irregular square of order $m$ at level $30$ gives an irregular
square at each order $2^km$ at the same level. Thus regularity for
all sufficiently large square orders at level $30$ implies regularity
at every square order there.
\end{corollary}
\begin{proof}
Fix a pair of rows that violates the test of Theorem~\ref{four}.
Repeating every term $2^k$ times multiplies both sides of the strict
inequality by $2^k$. In the square matrix
\[
                              H\otimes F_2^{\otimes k}
\]
take the same Walsh row for both members of the original pair.
Its signs cancel in their quotient, giving exactly the repeated
multiset. The tensor product has orthogonal rows and entries in
$\mathbb Z_{30}$.
\end{proof}

We can also randomize an explicit class of squares. In this experiment
all parameter choices give orthogonal rows, so we can sample the
parameters independently. Fix a square level-$30$ Butson matrix $H$ of order $m$
and the Walsh matrix $W=F_2^{\otimes k}$ of order $L=2^k$. For each
$b=1,\ldots,L$ choose an $m\times m$ diagonal matrix $D_b$, with
all $mL$ diagonal entries independent uniform $30$th roots.
The Di\c{t}\u{a} construction \cite{BBS,Dita} gives
\[
                         X=(W_{ab}D_bH)_{a,b=1}^L
\]
as an array of $m\times m$ blocks. Its order is $N=mL$.
For $L=2$ this reads
\[
 X=\begin{pmatrix}D_1H&D_2H\\D_1H&-D_2H\end{pmatrix}
\]
and the $2$ blocks in each row have independently chosen row phases.
The Walsh signs make the block rows orthogonal for every choice of
these phases. The same cancellation works for every $L=2^k$.

\begin{theorem}\label{square}
Every choice of phases gives a square level-$30$ Butson matrix.
The probability of irregularity satisfies
\[
                 P(X\text{ is irregular})\le60\binom N2 e^{-\frac{L}{1800}}
\]
under the uniform choice of phases. For fixed $H$ this proportion
decreases exponentially in the order.
\end{theorem}
\begin{proof}
Index a row by $(a,i)$, with $i$ its index in $H$. For $i\ne i'$ each
block quotient is a rotation of the vanishing quotient of rows $i,i'$
of $H$. For $i=i'$ and $a\ne a'$, the quotient is a Walsh row
quotient with every sign repeated $m$ times. Its terms already partition
into antipodal pairs. This proves orthogonality and settles regularity
for the latter pairs.

For $i\ne i'$ fix a root $z$ and count its occurrences. Within one
block the $m$ entries share a common rotation, so we average over
blocks. The fraction $Y_b$ of entries equal to $z$ in block $b$ lies
in $[0,1]$. Its mean is $1/30$ because the ratio of the $2$ diagonal
phases is uniform. Different blocks use independent phases. Applying
Hoeffding's inequality to the $L$ block fractions gives
\[
        P\!\left(\left|\frac{1}{L}\sum_b Y_b-\frac{1}{30}\right|\ge\frac{1}{60}\right)
                         \le 2e^{-\frac{L}{1800}}
\]
for this choice of $z$. Unless one of the $30$ bounds fails, every
count lies between $N/60$ and $N/20$. Corollary~\ref{three} then gives
a regular quotient. Summing over roots and row pairs finishes the proof.
\end{proof}

For fixed $W,H$ the blocks of $X$ recover its phases, so the
parameter count gives the uniform distribution on this class of
ordered matrices. The estimate concerns this Di\c{t}\u{a} class only;
it gives no bound for a uniform element of $B(N,30)$. Regularity for
square Butson matrices in general remains open.

Let us now return to prescribed rows. For any partial matrix write
$C(H)$ for the number of completions,
counting row order and phases, and put $C(H)=1$ at full height.
Choosing the next row gives the recursion
\[
                       C(H)=\sum_v C\!\begin{pmatrix}H\\v\end{pmatrix}
\]
with one summand for each of the $R(H)$ possible next rows.
Theorem~\ref{extension} estimates the number of summands at a typical
matrix of fixed height and level. To count paths all the way to the
square, one needs the number of continuations from each summand.

For Walsh matrices an expansion on the missing Fourier rows, as in
\cite[Section 3]{Prime}, sometimes evaluates the recursion exactly.
Write $\chi_a(x)=(-1)^{a\cdot x}$ for the Walsh rows on $\mathbb F_2^d$,
so $N=2^d$.

\begin{proposition}\label{walsh}
Delete the rows indexed by a nonempty set $S\subset\mathbb F_2^d$
from the Walsh matrix. Suppose that distinct unordered pairs of
distinct elements of $S$ have distinct sums. Then
\[
                       R(H)=2|S|,\quad C(H)=2^{|S|}|S|!
\]
for the remaining matrix $H$ at level $2$.
\end{proposition}
\begin{proof}
An orthogonal candidate lies in the real span of the missing characters,
so $v=\sum_{a\in S}c_a\chi_a$. Its entries are signs, hence $v^2=1$
entrywise. Since $\chi_a\chi_b=\chi_{a+b}$, the coefficient at a
nonzero pair sum gives
\[
                                2c_ac_b=0
\]
for every $a\ne b$, since the hypothesis excludes any other unordered
pair with that sum. Exactly one coefficient survives and it is $\pm1$.
We may therefore choose any missing character with either sign.
The unused indices still satisfy the same hypothesis, so all orders
and independent sign choices are allowed.
\end{proof}

The script \texttt{walshcheck.py} checks the proposition by testing
all $2^{16}$ sign rows against the retained rows of $F_2^{\otimes4}$.
For $S=\{1,2,4,8\}$ it gives $R(H)=8$ and $C(H)=384$.
It also tests $S=\{1,2,3\}$ and $S=\{0,5,10\}$. For
$S=\{1,2,4,7\}$, where pair sums repeat, it finds $R(H)=16$
instead of $2|S|=8$.

With just one row missing, the geometry determines its direction.
At level $2$ this completion is classical. For $4\mid N$, Hall
\cite{Hall} proved completion with up to $4$ missing rows, and
Verheiden \cite{Verheiden} extended this to $7$ missing rows.
The work in \cite{BS} relates completion to the projections
onto row quotients and gives a cofactor criterion. Wang, Li, Fei and
Zheng \cite{Wang} proved completion on the circle for every
$(N-1)\times N$ partial complex Hadamard matrix. For Butson counts one
must also locate the entries of the last row among roots of unity.

\begin{proposition}\label{last}
For even $q$ and $N\ge2$, every $(N-1)\times N$ partial Butson matrix
at level $q$ has exactly $q$ choices for its last row. In particular
\[
                         |B(N,q)|=q |B_{N-1}(N,q)|
\]
for every such order and level.
\end{proposition}
\begin{proof}
Set $K=NI-H^*H$. Since the rows of $H/\sqrt N$ are orthonormal,
$K/N$ projects onto the remaining $1$-dimensional space. Each diagonal
entry of $K$ is $N-(N-1)=1$, so
\[
                               K=z^*z
\]
for a row of unit-modulus entries, unique after imposing $z_1=1$.
Now $z_j=K_{1j}$ lies in $\mathbb Z[w]$, with $w=e^{2\pi i/q}$.
Every automorphism of $\mathbb Q(w)$ commutes with conjugation and
takes $H$ to another partial Butson matrix. Applying the same argument
there shows that all conjugates of $z_j$ have modulus $1$.

To see that $z_j$ is a root of unity, use Kronecker's argument. The monic
polynomials formed from the conjugates of the successive powers have
integer coefficients of bounded size and bounded degree, so only
finitely many powers are possible. For even $q$ every root of unity
in $\mathbb Q(w)$ belongs to $\mathbb Z_q$. Indeed a root of order $t$ in
this field gives $\varphi(lcm(q,t))=\varphi(q)$, whereas
every proper multiple of an even $q$ has larger totient.
The normalized $z$ therefore completes $H$ and its $q$ scalar
multiples exhaust the choices at this level.
\end{proof}

For odd $q$ the same proof puts the normalized last row in $\mathbb Z_{2q}$.
For instance the row $(1,1)$ requires the sign change $-1$ to extend,
which forces doubling for odd $q$.

At width $4$, for example, take
\[
 H=\begin{pmatrix}
 1&1&1&1\\
 1&1&-1&-1\\
 1&-1&1&-1
 \end{pmatrix},\qquad
 z=\begin{pmatrix}1&-1&-1&1\end{pmatrix}
\]
so that $4I-H^tH=z^tz$. The missing row is $z$ or $-z$ at level $2$.
This is the simplest instance of recovering the last direction from
the projection, without searching through all sign rows.

With $r$ rows missing, $K/N$ projects onto an $r$-dimensional space
and has constant diagonal $r/N$. A completion now amounts to finding
a factorization
\[
                               NI-H^*H=Z^*Z
\]
with $Z$ an $r\times N$ matrix over $\mathbb Z_q$. Indeed the $r$ nonzero
eigenvalues of $K$ are all $N$, so $ZZ^*=NI_r$. The range of $Z^*$
is the range of $K$, namely $\ker H$, giving $HZ^*=0$. Thus the
factorization supplies exactly the missing orthogonal rows.

\end{document}